\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An exact recurrence for extremal binary deletion-ball intersections},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\bits}{\{0,1\}}
\newcommand{\coef}[1]{[z^{#1}]}

\title{An exact recurrence for extremal binary deletion-ball intersections}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The maximum intersection of two deletion balls determines the
worst-case number of distinct reads needed for unique reconstruction
in a deletion-correcting code. Let \(N(n,\ell,s)\) be this maximum
for pairs of binary words of length \(n\) with longest common
subsequence of length at most \(n-\ell\). Fix the separation \(\ell\)
and radius cap \(T\) with \(1\leq\ell\leq T\). For every sufficiently
large \(n\), one pair attains the maxima simultaneously at radii
\(0\leq s\leq T\). These maxima are the first \(T+1\) coefficients
of \(\lambda(z)^n C_{\ell,T}(z)\), where
\(\lambda(z)=(1+\sqrt{1+4z})/2\). In particular,
\(N(n,\ell,t)=N(n-1,\ell,t)+N(n-2,\ell,t-1)\) eventually for
every fixed \(\ell\leq t\leq T\). In a greedy subsequence scan,
extending any sufficiently long alternating interval multiplies
the intersection profile by the same factor \(\lambda(z)\).
A finite comparison of profiles at a common length computes
the integer polynomial \(C_{\ell,T}\) and the cutoff. At separation
three and fixed radius at least five, the resulting upper bound
matches the first two terms of the known lower bound.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

Deleting symbols preserves their order but hides their positions.
Levenshtein's reconstruction problem asks how many distinct
deletion reads guarantee unique recovery \cite{levenshtein}.
We prove an eventual recurrence for the maximum intersection
at every fixed binary separation and deletion radius. The same pair of centers
witnesses the worst case at all radii through any fixed cap once
the word length is sufficiently large.

For \(x\in\bits^n\) and \(0\leq s\leq n\), let \(D_s(x)\) be the set
of distinct words obtained by deleting exactly \(s\) symbols from \(x\).
Write \(I_s(x,y)=|D_s(x)\cap D_s(y)|\). For \(1\leq\ell\leq n\),
call \((x,y)\) admissible if \(I_{\ell-1}(x,y)=0\). Equivalently,
its longest common subsequence has length at most \(n-\ell\).
Admissibility implies \(I_s(x,y)=0\) for all \(s<\ell\), since further
deletions from a common subsequence give shorter common subsequences.
Define
\[
  N(n,\ell,s)=\max\{I_s(x,y):x,y\in\bits^n,\ (x,y)
       \text{ admissible}\}.
\]
The set of admissible pairs contains \((0^n,1^n)\).
In an \((\ell-1)\)-deletion-correcting code, the balls of radius
\(\ell-1\) about distinct codewords are disjoint. For such codes,
\(N(n,\ell,s)+1\) distinct \(s\)-deletion reads guarantee unique
recovery whenever that many reads are supplied. An admissible
maximizing pair itself forms a two-word code with \(N(n,\ell,s)\)
common reads, so the guarantee is sharp over the class of codes.

The first exact formulas were obtained for separations one and
two \cite{levenshtein,gabrysyaakobi}. Pham, Goyal, and Kiah
\cite{phamgoyalkiah} determined the leading term
\(\binom{2\ell}{\ell}n^{t-\ell}/(t-\ell)!\) for fixed \(\ell<t\),
proved eventual equality to \(\binom{2\ell}{\ell}\) on the
diagonal, and conjectured the recurrence below in equation~(8)
of their preprint. To pass from a recurrence for particular
pairs to a recurrence for the maximum, one needs to control
how the maximizing pairs vary with the radius.

\begin{theorem}\label{thm:main}
Fix integers \(1\leq\ell\leq T\). There are a computable integer
\(n_0(\ell,T)>T\) and a computable polynomial
\(C_{\ell,T}\in\mathbb Z[z]\) of degree at most \(T\) such that for
every integer \(n\geq n_0(\ell,T)\) and every \(0\leq s\leq T\),
\begin{equation}\label{eq:profile}
  N(n,\ell,s)=\coef{s}\lambda(z)^n C_{\ell,T}(z),
  \qquad \lambda(z)=\frac{1+\sqrt{1+4z}}{2}.
\end{equation}
The square root is the formal series with constant term \(1\).
For each such \(n\), one admissible pair in \(\bits^n\) attains
all the maxima in \eqref{eq:profile}. In particular, for fixed
integers \(1\leq\ell\leq t\) and \(n\geq n_0(\ell,t)+2\),
\begin{equation}\label{eq:recurrence}
  N(n,\ell,t)=N(n-1,\ell,t)+N(n-2,\ell,t-1).
\end{equation}
\end{theorem}

At separation three, Wang, Fang, Li, and Fu
\cite[Theorem~6]{wangfanglifu} proved \(N(n,3,4)=20n-166\)
for every \(n\geq13\). They also gave the explicit lower bound
\(M(n,t)\) in \eqref{eq:wang-lower} for
\(n\geq\max\{13,t+8\}\) and \(t\geq5\). Its first two
coefficients give the terms in the next result.

\begin{corollary}\label{cor:distance}
For every fixed integer \(t\geq5\), the extremal intersection
satisfies the matching second-order upper bound
\begin{equation}\label{eq:asymptotic}
  N(n,3,t)\leq 20\frac{n^{t-3}}{(t-3)!}
     -(30t+46)\frac{n^{t-4}}{(t-4)!}+K_t n^{t-5}
\end{equation}
for some constant \(K_t\) and every sufficiently large \(n\).
In particular, \(N(n,3,t)=M(n,t)+O_t(n^{t-5})\).
\end{corollary}

Table~\ref{tab:scope} places these conclusions alongside the
known exact cases. The conjecture \(N(n,3,t)=M(n,t)\) for
every \(t\geq5\) and \(n\geq t+8\) remains open
\cite[Conjecture~1]{wangfanglifu}.

\begin{table}[htbp]
\centering\small
\caption{Exact formulas and asymptotic results for binary centers.
The parameters \(\ell\) and \(t\) are held fixed in the eventual
and asymptotic statements.}\label{tab:scope}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Parameters & Result \\
\midrule
\(\ell=1,2\) & Exact formulas in single-ball sizes hold for \(n>t\)
at separation one and \(n\geq\max\{8,2t+1\}\) at separation two.
Substituting the single-ball recurrence gives the intersection
recurrence \cite{levenshtein,gabrysyaakobi}. \\
\(t=\ell\) & The value \(\binom{2\ell}{\ell}\) for \(n\geq4\ell-2\)
and vanishing at radius \(\ell-1\) give the eventual recurrence
\cite{phamgoyalkiah}. \\
\((\ell,t)=(3,4)\) & Pham, Goyal, and Kiah \cite{phamgoyalkiah} proved \(N(n,3,4)\leq20n-150\) for \(n\geq9\); Wang, Fang, Li, and Fu \cite[Theorem~6]{wangfanglifu} established the exact value \(20n-166\) from \(n=13\). \\
\(\ell=3,\ t\geq5\) & The construction for \(M(n,t)\) gives the
first two terms from below \cite{wangfanglifu}.
Corollary~\ref{cor:distance} gives the matching upper bound. \\
\(1\leq\ell\leq t\) & The known leading term \cite{phamgoyalkiah}
extends to an exact eventual polynomial in \(n\) computed by
Theorem~\ref{thm:main}, with a common extremizer through a fixed cap. \\
\bottomrule
\end{tabularx}
\end{table}

The proof bounds the number of equal adjacencies needed in an
extremizing pair using a maximal-subsequence decomposition
\cite{sunge} and an alternating-tail construction
\cite{phamgoyalkiah}. Each remaining pair belongs to one of
finitely many families specified by its short intervals and
the boundaries of its long alternating intervals.
Lemma~\ref{lem:transfer} gives the same multiplier \(\lambda(z)\)
for each added position in any long interval. At a common
base length, a finite search selects the admissible profile with
lexicographically largest coefficients in increasing degree.
The coefficients of the multiplier's powers count independent
sets on a cycle. Their relative growth makes the selected profile
optimal at every radius beyond an explicit cutoff, and multiplication
by \(\lambda(z)^{-L}\) converts the base profile at length \(L\)
to \(C_{\ell,T}(z)\).

At fixed separation two, Wang, Li, and Fu \cite{wanglifuqary}
give exact intersection sizes for alphabets of size at least four
at sufficiently large lengths and characterize the extremizing
pairs for alphabets of size at least three. Here binary alternation
supplies the transfer for arbitrary fixed separation.
Two other reconstruction settings illustrate how the read model
affects the threshold. Zhong and Zhang
\cite{zhongzhang} show that subhypermatrices of order
\(O(n^{D/(D+1)})\) suffice to reconstruct a \(D\)-dimensional
hypermatrix of order \(n\) from its complete multiset of those
subhypermatrices. Erickson et al.\
\cite{ericksonetal} show that the set of two-minors determines every
standard Young tableau of size at least eight, with a sharp threshold.
In combinatorics on words, Shallit, Shur, and Zorcic
\cite[Theorem~15 and Section~3]{shallitshurzorcic} show that
cubefree clipped Thue--Morse morphisms exist at every length
except \(3\cdot2^j\) for \(j\geq0\), and use finite automata
to verify structural properties of these words.
Shi et al.\ \cite{shietal} use a characterization of binary
self-orthogonal codes meeting the Griesmer bound to determine
optimal minimum distances in dimension seven. The transfer here gives exact
eventual values for the intersection itself, and hence for the
distinct-read threshold.

\section{Equal adjacencies in extremizing pairs}\label{sec:runs}

Fix \(1\leq\ell\leq T\). Let \(r(w)\) denote the number of runs
(maximal constant intervals) of \(w\), with \(r(\epsilon)=0\).
An \(n\)-bit word has \(n-r(w)\) equal adjacencies. Deleting one
symbol cannot increase the number of runs and decreases it by
at most two. An endpoint deletion decreases it by at most one.

A greedy embedding matches each output bit at the first occurrence
after the preceding match. Induction along the output shows that
its matched positions are no later than those of any other embedding.
Within a run its matched positions form an initial segment. In fact,
if a skipped position preceded a match in the same run, the first
such match after that skip could have used the skipped position.
The numbers of deletions from each run therefore determine the output.
Counting nonnegative deletion counts by stars and bars gives the
run bound used by Sun and Ge \cite[Lemma~3.6]{sunge},
\begin{equation}\label{eq:runball}
  |D_d(w)|\leq \binom{r(w)+d-1}{d}\qquad (r(w)\geq1).
\end{equation}

\begin{lemma}\label{lem:maximal}
For binary words of lengths \(u+a\) and \(u+b\), with \(u,a,b\geq0\),
there are at most \(\binom{a+b}{a}\) distinct maximal common
subsequences of length \(u\). Here a common subsequence is maximal
if no longer common subsequence contains it.
\end{lemma}

\begin{proof}
We follow Sun and Ge \cite[Lemma~3.3]{sunge} and induct on
the sum of the input lengths. If \(uab=0\), there is at most
one candidate. For equal first bits \(c\), every maximal
output starts with \(c\), since otherwise \(c\) could be prepended.
Remove the first bit of both inputs and of the output. The shorter
output embeds in both tails by greedy matching. Any common
extension in those tails would extend the original output after
prepending \(c\). This is an injection into maximal outputs counted
with parameters \((u-1,a,b)\). For differing first bits, partition
the outputs by first bit. Each part skips the first bit of one
input and remains maximal in the shorter pair. The two bounds
\(\binom{a+b-1}{a}\) and \(\binom{a+b-1}{a-1}\) sum to the
desired bound.
\end{proof}

Put \(H=\binom{2\ell}{\ell}\). Following the decomposition of Sun
and Ge~\cite[Lemma~3.5]{sunge}, for an admissible pair each common
output of radius \(s\) lies in a maximal one at some radius
\(j\in[\ell,s]\). This follows by taking a longest common
subsequence that contains that output. Consequently
\(I_\ell(x,y)\leq H\). For \(s>\ell\), let \(d=s-\ell\) and
\(R=\min(r(x),r(y))\). The maximal outputs at radius \(\ell\)
each have at most \(R\) runs. Using \eqref{eq:runball} for their
descendants and counting position subsets for descendants of
the other maximal outputs gives, when \(n>s\),
\begin{equation}\label{eq:upper}
  I_s(x,y)\leq H\binom{R+d-1}{d}
       + \sum_{j=\ell+1}^s\binom{2j}{j}\binom{n-j}{s-j}.
\end{equation}

For the lower bound we use the seeds and alternating tail of
Pham, Goyal, and Kiah \cite[Section~IV of the preprint]{phamgoyalkiah}.
The seeds of length \(L_0=4\ell-2\) are
\[
  u=(10)^{2\ell-1},\qquad v=(01)((10)(01))^{\ell-1}.
\]
Their run counts are \(L_0\) and \(2\ell\), respectively.
Suppose \(\ell\geq2\) and there is a common output after
\(\ell-1\) deletions per side. If its embedding in \(u\) deletes
the first bit, make that deletion first. The output retains at
least \(L_0-1-2(\ell-2)=2\ell+1\) runs, more than \(v\) has.
If that embedding keeps the first bit, the embedding in \(v\)
deletes its first bit, a singleton run. The output then has at
most \(2\ell-1\) runs from \(v\) and at least
\(L_0-2(\ell-1)=2\ell\) runs from \(u\). Both cases are impossible.
For \(\ell=1\) the seeds are distinct, so they are admissible as well.

Delete \(\ell\) of the \(2\ell\) positions in the displayed
\(01\) blocks of \(v\). Each retained block followed by its
separator \(10\) gives one of \(0110,010,110,10\), a prefix-free
set. Reading these strings recovers the choices up to the final
block, whose remainder is one of \(01,0,1,\epsilon\). The \(H\)
choices thus give distinct outputs. A retained block of length
\(k\in\{0,1,2\}\) embeds in \((10)^k\). The retained blocks have
total length \(\ell\), and the \(\ell-1\) separators are already
\(10\), so each output embeds in \(u\).

Append the same alternating tail of length \(m=n-L_0\) to both
seeds. Appending a shared bit increases the longest common
subsequence length by one. Appending it to a former longest
output proves the lower bound. For the upper bound, an output
using either new last position becomes common to the original
pair when its last bit is removed. An output using neither is
already common to the original pair. Iteration proves admissibility
of the extended pair. Each center has at most \(L_0\) equal
adjacencies. When \(m\geq 2d\), an alternating tail has at least
\(\binom{m-d}{d}\) distinct outputs after \(d\) deletions. Among
its \(m-d\) matches choose \(d\) to skip one bit before matching.
These choices give different greedy embeddings because every
skipped bit is opposite to the matched bit. Concatenating the
seed and tail outputs is injective because the seed output length
is fixed. Thus
\begin{equation}\label{eq:lower}
  N(n,\ell,\ell+d)\geq H\binom{n-L_0-d}{d}
  \qquad (n\geq L_0+2d).
\end{equation}
In particular, the extended seeds attain \(N(n,\ell,\ell)=H\).

\begin{lemma}\label{lem:bounded}
There are computable \(K\) and \(n_{\mathrm{run}}\), depending only on
\(\ell,T\), such that for every \(n\geq n_{\mathrm{run}}\) and
\(0\leq s\leq T\) a maximizing admissible pair has at most \(K\)
equal adjacencies in each center.
\end{lemma}

\begin{proof}
Take \(n_{\mathrm{run}}=\max\{T+1,L_0+2(T-\ell)\}\).
The extended seeds give the claim at \(s\leq\ell\) with bound \(L_0\).
For \(s>\ell\), write \(d=s-\ell\), \(a=L_0+2d-1\), and
\(B_s=\sum_{j=\ell+1}^s\binom{2j}{j}\). At an extremizer,
\eqref{eq:upper} and \eqref{eq:lower} imply
\[
  (n-a)^d\leq (R+d-1)^d+\frac{d!}{H}B_s n^{d-1}.
\]
The difference of powers formula gives
\[
\begin{aligned}
  (n-R)n^{d-1}
  &\leq n^d-R^d\\
  &\leq
    \left(da+d(d-1)2^{d-1}+\frac{d!}{H}B_s\right)n^{d-1}.
\end{aligned}
\]
For the second inequality use \(n^d-(n-a)^d\leq da n^{d-1}\)
and \(R+d-1\leq2n\) in the difference
\((R+d-1)^d-R^d\). Since \(n-R\) is the larger of the two
equal-adjacency counts, take \(K\) to be the largest of \(L_0\)
and the ceilings of the displayed constants for \(\ell<s\leq T\).
\end{proof}

\section{Transfer across alternating intervals}\label{sec:transfer}

Work in \(A=\mathbb Z[z]/(z^{T+1})\). For two length-\(n\) words
with \(n>T\), define their profile by
\[
  F_{x,y}=\sum_{s=0}^T I_s(x,y)z^s\in A.
\]
At the cut after \(q\) processed positions of \(x\), keep a state
\((h,e)\) with \(0\leq h\leq T\) and \(-T\leq e\leq T\).
The last matched positions in \(x,y\) are \(i=q-h\) and \(j=i+e\).
The initial state at \(q=0\) is \((0,0)\), with last matched
positions both zero. For \(0\leq q<n\), allow a transition only
from states with \(0\leq i,j\leq n\). The two transition rules are
as follows.

\begin{enumerate}
\item Skip position \(q+1\) of \(x\) with weight \(z\), going
to \((h+1,e)\) if \(h<T\).
\item Match \(x_{q+1}\) with weight \(1\) if it does not appear
among \(x_{i+1},\ldots,x_q\). Find its first occurrence \(j'\)
in \(y\) after \(j\), searching up to \(\min(n,j+T+1)\).
If found and \(|j'-(q+1)|\leq T\), go to \((0,j'-(q+1))\).
\end{enumerate}

Sum over all states at \(q=n\). Each path with \(s\leq T\) skips
gives an output of length \(n-s\) embedded greedily in both words.
The output determines both embeddings and hence the whole path,
including any trailing skips in \(x\). Conversely, for such a
common output, its greedy embeddings skip at most \(s\) bits
in each word. At a matched bit the offset is the difference
of the numbers of skipped bits so far, so it lies in \([-T,T]\).
No jump in \(y\) exceeds \(s+1\), and no stretch of skips in \(x\)
exceeds \(s\). Thus the unique path for every common output
survives, and the sum is \(F_{x,y}\).

All transition tests at cut \(q\) use the window of offsets
\([-2T,2T+1]\) from \(q\). Indeed \(j=q-h+e\) and the search
ends at most at \(j+T+1\). The window records the marker at
position \(0\) and the out-of-range positions as well as the
real columns. Complementing both bits throughout the window
preserves every symbol test.

Consider an interval \(a+1,\ldots,b\) on which both words
alternate, and set \(G=2T+3\). At any cut
\(a+G\leq q\leq b-G\), only \(h=0,1\) can occur on a path
contributing through degree \(T\). If \(h\geq2\), the last two
skipped bits are opposite, so no subsequent match can pass the
test in \(x\). Skipping the remaining \(n-q\geq G\) positions
would exceed the cap. Both \(i\) and \(j\) lie inside the
interval, by the bounds on \(h,e\) and the margin \(G\).
Their bits agree, so \(e\equiv\rho\pmod 2\), where
\(\rho=x_{a+1}\oplus y_{a+1}\) and \(\oplus\) denotes addition
modulo two.

Restrict to these states at all the indicated cuts. For a step
with both endpoints among those cuts, a match from \(h=0\) uses
\(j+1\), while a skip gives \(h=1\). From \(h=1\), the next
bit equals the last matched bit in \(x\) and differs from the
skipped bit. Its first match in \(y\) is \(j+2\). This jump is
allowed since \(T\geq1\). Both match transitions preserve \(e\).
For each allowed \(e\), the block with row and column states
ordered by \(h=0,1\) is therefore
\begin{equation}\label{eq:block}
 M=\begin{pmatrix}1&z\\1&0\end{pmatrix}.
\end{equation}

The series \(\lambda\) is the unique solution of
\(\lambda^2=\lambda+z\) with constant term \(1\). To see its
integrality directly, write \(\lambda=1+u\), so \(u+u^2=z\)
determines its coefficients successively in \(\mathbb Z\).
In \(A\) put \(\mu=1-\lambda\) and
\(P=(M-\mu I)/(\lambda-\mu)\). The denominator is a unit.
Since \(M^2=M+zI\), we have \((M-\lambda I)(M-\mu I)=0\).
It follows that \(P^2=P\), \(MP=\lambda P\), and
\(M(I-P)=\mu(I-P)\). As \(z\) divides \(\mu\),
\begin{equation}\label{eq:projection}
  M^k=\lambda^k P\qquad(k\geq T+1).
\end{equation}

\begin{lemma}[Alternating-interval transfer]\label{lem:transfer}
Split the paired columns into maximal intervals on which both
words alternate. Call an interval long if its length is at least
\(U=2(2T+3)+T+1\). Extend any long interval by one column,
keeping the initial column and the componentwise XOR on each
edge between intervals fixed. The boundary step matrices of the
scan, whose windows have width \(4T+2\), are preserved, and the
profile is multiplied by \(\lambda\) in \(A\). This holds for
either interval if two long intervals share a boundary.
\end{lemma}

\begin{proof}
In a long interval \(a+1,\ldots,b\), call the steps between
cuts \(a+G\) and \(b-G\) interior steps. The restrictions at
these cuts depend only on \(\rho=x_{a+1}\oplus y_{a+1}\),
which is constant in the interval. The interior product in
each allowed offset is \(M^{b-a-2G}=\lambda^{b-a-2G}P\) by
\eqref{eq:projection}, since \(b-a\geq U\).
All other steps are boundary steps.

Index a boundary step by its interval and its distance from
the start of a short interval or from the corresponding end
among the first and last \(G\) positions of a long interval.
These indices and their order survive an extension. At a step
in the first \(G\) positions, the rightmost position in its
window is at most \(a+G+2T<b\). At a step in the last \(G\)
positions, the leftmost position is at least \(b-G-2T>a\).
A window entering a different long interval from either end
cannot reach the other end's boundary edge, since \(4T+2<U\).
Thus, for each indexed step, the visible inter-interval edges
and word-boundary markers stay at the same offsets from the cut.
In particular, a window straddling the edge between two long
intervals sees the same portions measured from their adjacent
ends, whichever interval was extended.

The XOR labels on the visible edges prescribe the columns
up to the choice of the first real column in the window.
Its XOR between the two words is determined by the initial
column and the inter-interval edges preceding it, so an
extension can change this column only by complementing both
bits. In that case every real column in the window is
simultaneously complemented. Both possibilities preserve the
scan tests and hence the indexed boundary step matrices.

For example, take neighboring long intervals and an edge labelled
\((1,0)\). In the displays below the vertical bar marks this
edge and each pair of bits is one column. Increase the first
interval's length by one at that edge. The start column of
the second interval and every column after it are complemented:
\[
 \cdots\;00\;11\mid01\;10\;\cdots
 \quad\longmapsto\quad
 \cdots\;11\;00\mid10\;01\;\cdots .
\]
The two displayed neighborhoods, read relative to the bar,
are simultaneous complements. If the second interval is
extended at its far end, the neighborhood of the shared edge
is preserved there, and the same argument applies at the far end.

The restrictions and every boundary matrix are thus fixed.
Only the extended interval's interior exponent grows, by one.
Its scalar factor multiplies the full profile by \(\lambda\).
\end{proof}

\section{Finite families and simultaneous maximization}\label{sec:families}

Write \(w_i=(x_i,y_i)\) and mark an edge \(i,i+1\) when
\(w_i\oplus w_{i+1}\neq(1,1)\), using componentwise XOR.
The marked edges split the pair into maximal jointly alternating
intervals. If each word has at most \(K\) equal adjacencies,
there are at most \(2K+1\) intervals.

Describe a family by the initial column,
the ordered list of marked XOR values, and the interval lengths,
with lengths below \(U\) recorded exactly and lengths at least
\(U\) recorded as long. Any choice of lengths for the long
intervals determines a pair, since every edge within an interval
has XOR \((1,1)\).

\begin{lemma}\label{lem:family}
For each family with a long interval there is a fixed
\(C_{\mathcal F}\in A\) such that every length-\(n\) realization
has \(F_{x,y}=\lambda^n C_{\mathcal F}\).
\end{lemma}

\begin{proof}
Let \(L_{\mathcal F}\) be the length obtained by giving each
long interval its minimum length \(U\), and let \(F_{\min}\)
be that realization's profile. All other realizations are
obtained by extensions as in Lemma~\ref{lem:transfer}, so
their profiles are \(\lambda^{n-L_{\mathcal F}}F_{\min}\).
Take \(C_{\mathcal F}=\lambda^{-L_{\mathcal F}}F_{\min}\)
in \(A\), where \(\lambda(0)=1\) makes the inverse well defined.
\end{proof}

There are finitely many families with at most \(2K+1\) intervals.
Keep those with at least one long interval and set
\begin{equation}\label{eq:base}
  L=\max\{n_{\mathrm{run}},(2K+1)U\}.
\end{equation}
Every retained family can be realized at every \(n\geq L\):
set each long length to \(U\) and add the surplus to the first
long interval. A family with only short intervals has total
length at most \((2K+1)(U-1)<L\).
Write \(F_{\mathcal F,L}\) for the profile of a realization at
length \(L\). By Lemma~\ref{lem:family}, each length-\(n\)
realization has profile \(\lambda^{n-L}F_{\mathcal F,L}\).
The unit \(\lambda^{n-L}\) preserves vanishing of all coefficients
below \(\ell\). Hence admissibility is constant within each
retained family. Lemma~\ref{lem:bounded} guarantees a maximizing
admissible pair in these families at each radius for every
\(n\geq L\).

For \(m\geq4T\), put \(p_j(m)=\coef{j}\lambda^m\) for
\(0\leq j\leq T\). The trace of \(P\) is
\((1-2\mu)/(\lambda-\mu)=1\), so
\(\lambda^m=\operatorname{tr}(M^m)\) in \(A\). Expanding the
trace gives cyclic lists of \(m\) states \(0,1\), with weight
zero for adjacent \(1\)'s and a factor of \(z\) for each \(1\)
in every other list. Thus \(p_j(m)\) counts size-\(j\) independent
sets on the cycle with \(m\) labelled vertices, with \(p_0(m)=1\).
For \(j>0\), choose a distinguished selected vertex and count
the positive gaps of unselected vertices. These gaps form a
composition of \(m-j\) into \(j\) parts. Dividing the count
by the \(j\) choices of distinguished vertex yields
\begin{equation}\label{eq:cycle}
  p_j(m)=\frac{m}{j}\binom{m-j-1}{j-1}
        =\frac{m}{m-j}\binom{m-j}{j}\qquad(1\leq j\leq T).
\end{equation}
For \(1\leq j\leq T\) the ratio, including \(j=1\), satisfies
\begin{equation}\label{eq:ratio}
 \frac{p_j(m)}{p_{j-1}(m)}
   =\frac{(m-2j+2)(m-2j+1)}{j(m-j)}
   \geq \frac{m}{4T}.
\end{equation}
Here the numerator factors are at least \(m/2\) and the
denominator is at most \(Tm\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose an admissible family whose base profile \(F_*\) is largest
in lexicographic order, reading coefficients in increasing degree.
For any competing admissible family with a different
profile, let \(k\) be the first differing degree and write
\(\delta_i\) for the coefficient differences between \(F_*\)
and the competitor. Then \(\delta_k\geq1\) by integrality.
Every profile coefficient at radius \(i\) is at most
\(\binom{L}{i}\leq B=L^T\), so \(|\delta_i|\leq B\).
Take \(m=n-L\geq8T(B+1)\). By \eqref{eq:ratio}, at every
\(s\geq k\) the terms arising from degrees above \(k\) satisfy
\begin{equation}\label{eq:dominance}
 \left|\sum_{i=k+1}^{s}\delta_i p_{s-i}(m)\right|
 \leq B p_{s-k}(m)\sum_{j=1}^{s-k}(B+1)^{-j}
 <p_{s-k}(m).
\end{equation}
The term from degree \(k\) is at least \(p_{s-k}(m)>0\).
The difference after multiplication by \(\lambda^m\) is
therefore positive for \(s\geq k\) and zero for \(s<k\).
Identical base profiles give identical profiles at length \(n\).
Thus the chosen family attains every maximum for
\(n\geq n_0=L+8T(B+1)\).

To compute \(C_{\ell,T}\), enumerate the retained families,
compute their length-\(L\) profiles by the scan of
Section~\ref{sec:transfer}, and compare the admissible ones.
Take the representative of degree at most \(T\) of
\(\lambda^{-L} F_*\) in \(A\). This proves \eqref{eq:profile}.
Finally \(\lambda^n=\lambda^{n-1}+z\lambda^{n-2}\).
Taking the coefficient of degree \(t\) after multiplication by
\(C_{\ell,t}\) gives \eqref{eq:recurrence} once the three
lengths are at least \(n_0(\ell,t)\).
\end{proof}

\section{The second coefficient at separation three}\label{sec:second}

For fixed \(t\geq5\), put \(d=t-3\). Write \(D(m,j)\) for the
maximum size of a \(j\)-deletion ball for a single binary
word of length \(m\), with \(D(m,j)=0\) if \(j<0\).
The lower bound of Wang et al.\ \cite[Theorem~6]{wangfanglifu} is
\begin{equation}\label{eq:wang-lower}
\begin{aligned}
 M(n,t)={}&6D(n-6,d)+4D(n-8,d)+6D(n-9,d)+4D(n-11,d)\\
          &+2D(n-13,d-2)+D(n-13,d-3).
\end{aligned}
\end{equation}
The single-ball formula
\(D(m,j)=\sum_{i=0}^{j}\binom{m-j}{i}\)
\cite[Eq.~(2)]{gabrysyaakobi} gives, for fixed \(a,d\) with \(d\geq2\),
\[
 D(n-a,d)=\frac{n^d}{d!}-
  \left(a+\frac{3(d-1)}2\right)\frac{n^{d-1}}{(d-1)!}
  +O_{a,d}(n^{d-2}).
\]
Indeed the two highest degree terms in the sum are
\(\binom{n-a-d}{d}\) and \(\binom{n-a-d}{d-1}\). In
\eqref{eq:wang-lower}, the four weights at radius \(d\) sum
to \(20\) and the weighted length shifts sum to \(166\).
The remaining terms are \(O_t(n^{d-2})\), so
\begin{equation}\label{eq:wang-expansion}
 M(n,t)=20\frac{n^d}{d!}-
 \bigl(166+30(d-1)\bigr)\frac{n^{d-1}}{(d-1)!}
 +O_t(n^{d-2}).
\end{equation}

\begin{proof}[Proof of Corollary~\ref{cor:distance}]
Take \(\ell=3\) and \(T=t\) in Theorem~\ref{thm:main}.
The lower three coefficients of \(C_{3,t}\) vanish by
admissibility, and \(\coef{3} C_{3,t}=20\) by
Lemma~\ref{lem:maximal} and \eqref{eq:lower}.
Since \(\coef{1}\lambda^n=n\), Wang et al.'s identity
\(N(n,3,4)=20n-166\) for \(n\geq13\)
\cite[Theorem~6]{wangfanglifu} gives \(\coef{4} C_{3,t}=-166\).

For \(j\geq1\), equation~\eqref{eq:cycle} gives
\(p_j(n)=n\prod_{a=j+1}^{2j-1}(n-a)/j!\) for all sufficiently
large \(n\), with the empty product equal to one. The sum
of the roots of this polynomial is \(3j(j-1)/2\).
Equation~\eqref{eq:profile} now yields
\[
\begin{aligned}
 N(n,3,t)
  &=20p_d(n)-166p_{d-1}(n)+O_t(n^{d-2})\\
  &=20\frac{n^d}{d!}-
      \bigl(30(d-1)+166\bigr)\frac{n^{d-1}}{(d-1)!}
      +O_t(n^{d-2}).
\end{aligned}
\]
The terms from degrees five and higher have polynomial degree
at most \(d-2\). Substitution of \(d=t-3\) gives
\eqref{eq:asymptotic}, and comparison with \eqref{eq:wang-expansion}
gives \(0\leq N(n,3,t)-M(n,t)=O_t(n^{t-5})\).
\end{proof}

\appendix
\section{An alternative calculation at radius four}\label{app:radius}

Here we give a supplementary finite-state proof of Wang et al.'s
identity \cite[Theorem~6]{wangfanglifu} in the range \(n\geq179\).
If \(I_3\leq19\),
the maximal-output decomposition gives
\[
 I_4\leq19(n-3)+\binom84=19n+13\leq20n-166
 \qquad(n\geq179).
\]
Each radius-three output has at most \(n-3\) one-deletion descendants,
and Lemma~\ref{lem:maximal} bounds the additional maximal outputs
at radius four. Table~\ref{tab:radius-four} records the lengths
covered by each upper bound. The witness in \ref{app:witness}
attains \(20n-166\) for every \(n\geq13\).

\begin{table}[htbp]
\centering\small
\caption{Upper bounds for admissible pairs at separation three
in the supplementary calculation.}\label{tab:radius-four}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Radius-three layer & Bound on \(I_4\) & Range giving \(I_4\leq20n-166\) \\
\midrule
\(I_3\leq19\) & \(19n+13\) by maximal outputs & \(n\geq179\) \\
\(I_3=20\) & \(20(n-3)-106\) by the finite-state calculation & \(n\geq13\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Loss in a pair of suffixes}\label{app:loss}

For suffixes of lengths \(r+a,r+b\), with \(r\geq1\) and
\(0\leq a,b\leq3\), put \(H_{a,b}=\binom{a+b}{a}\).
A state is saturated if the longest common subsequence length is
\(r\) and exactly \(H_{a,b}\) distinct common words have length \(r\).
Let \(J\) count common words of length \(r-1\) and call \(rH_{a,b}-J\)
the loss. An admissible pair with \(I_3=20\) starts in a saturated
state with \(r=n-3\) and \(a=b=3\).

First handle \(r=1\). If a budget is zero, saturation requires
the shorter bit to occur in both suffixes and the loss is zero.
If both budgets are positive, saturation forces \(a=b=1\)
because \(H_{a,b}\) cannot exceed two. Both suffixes must then
contain both bits, and \(J=1\) counts the empty word, so the
loss is \(2-1=1\). In particular, the suffix pair \(01,10\)
is handled by this terminal rule. Both cases terminate without
forming children. For the remainder of the recursion assume
\(r\geq2\).

If one budget is zero, \(J\) is the shorter suffix's run count.
Deleting from the same run gives the same output, and if deletions
at \(i<j\) give the same output then comparing the bits at output
positions \(i\) through \(j-1\) shows that all input bits from \(i\)
through \(j\) are equal. Thus the loss counts equal adjacencies in
the shorter suffix. Match its head greedily in the longer suffix,
charging one if the shorter suffix begins with two equal bits and
zero otherwise. Use the first suffix as the shorter one at equal
lengths. Drop everything up to and including each match. This leaves
a saturated state at \(r-1\), with the longer budget reduced
by the number of skipped bits.

Suppose both budgets are positive and the heads differ. The
length-\(r\) outputs split by first bit with bounds \(H_{a,b-1}\)
and \(H_{a-1,b}\), by Lemma~\ref{lem:maximal} after dropping
the opposite head. Both bounds are attained by saturation and
Pascal's identity. In each suffix the second bit must be the
opposite head. Indeed, if matching the first head in the second
suffix skips \(d\geq2\) bits, its part is empty for \(d>b\) and
has size at most \(H_{a,b-d}<H_{a,b-1}\) otherwise. The other
requirement follows by interchanging the suffixes. For \(r\geq2\),
greedily matching each of the two heads gives two saturated
states at \(r-1\), with budgets \((a,b-1)\) and \((a-1,b)\).
A longer output of either new state could be prepended with
the matched bit, contradicting the original longest length.
The first-bit split likewise counts length-\((r-1)\) outputs
by the sum of the new \(J\)'s. Hence the loss is the sum of
the new losses plus \(H_{a,b}\).

For equal heads \(c\), all length-\(r\) outputs start with \(c\),
since otherwise \(c\) can be prepended. At \(r\geq2\), matching
the heads gives a saturated state at \(r-1\) with the same
budgets. The length-\((r-1)\) outputs starting with \(c\) are
counted by its \(J\). The other outputs are precisely its longest
outputs starting with \(1-c\). Their number \(h\) is \(H_{a,b}\)
if both new heads are \(1-c\), and zero if both are \(c\).
If the new heads differ, \(h=H_{a-1,b}\) when the first suffix
starts with \(c\), and \(h=H_{a,b-1}\) otherwise, by the
first-bit bounds just proved. The loss is the new loss plus
\(H_{a,b}-h\).

All charges in the recursion are nonnegative.

\subsection{Enumeration and stabilization}\label{app:enumeration}

Use zero-based indices and a virtual position \(p=n-r\). At
budgets \((a,b)\) the heads are at \(p-a,p-b\), and each match
increments \(p\). Store the multiplicities of the \(16\) budget
pairs in a vector \(v\) with a single unit entry at \((3,3)\)
at \(p=3\). At each step, apply the loss rules to each occupied
entry, multiply its charge by the multiplicity, and add the
multiplicity to each child entry. Reject failed required matches,
incompatible second bits at differing heads, or forbidden
terminal states.

In parallel test for a common output of length \(n-2\) with a set
\(S\) of budget pairs, initialized to \(\{(2,2)\}\) at \(p=2\).
If the heads of an entry agree, match them. Replacing the first
bit of any nonempty common output with this shared head preserves
its length. If they differ, try both heads as the first output
bit, matching it at its first occurrence in the other suffix within
that suffix's budget. Reduce the budget by the number of skipped
bits. The next set is the union of the successful targets.
The first-bit split and greedy embeddings prove that \(S\) is
nonempty after the final step precisely when the pair has a
common output at radius two.

For prefixes of length \(m\geq4\) form a map whose key stores
the last four columns, \(v\), and \(S\) before processing
\(p=m-1\). Its value is the minimum accumulated loss at that key.
Initialize the \(4^4\) prefixes of length four with zero loss,
\(v\) at \(p=3\), and \(S\) advanced through \(p=2\).
The following operations use exact integer arithmetic.
\begin{enumerate}
\item To form the map at \(m+1\), append each of the four
possible columns to each key. Using the lookahead at \(p+1\),
advance \(v,S\) through \(p\) with \(r\geq2\) in the loss
recursion. Add the weighted charges, discard rejected transitions
and values at least \(106\), and update the column history.
Keep the minimum loss at each resulting key.
\item To test a terminal at \(m\), apply the \(r=1\) loss
rules at \(p=m-1\), advance \(S\) once more, and reject failed
loss tests or a nonempty final \(S\). Add the weighted terminal
charge to each surviving key's value.
\end{enumerate}
No head lies before \(p-3\), every required greedy match in
a longer suffix is at or before \(p\), and a second-bit test
can use position \(p+1\). Thus the stored history suffices.

The map sizes at \(m=4,\ldots,15\) are
\[
 256,\ 384,\ 512,\ 640,\ 792,\ 1000,\ 1360,\ 1904,\
 2340,\ 2548,\ 2604,\ 2624.
\]
Every passing terminal for \(m=13,14,15\) has loss at least
\(106\). The maps at \(m=15\) and \(m=16\) agree on their
keys and on every stored value. A separate implementation gives
the same fixed-point equality and a minimum passing terminal
loss of \(106\) at each of \(m=13,14,15,16\). Since all transitions and
terminal tests depend only on the key, the map and its terminal
test remain fixed thereafter. Any admissible pair with \(I_3=20\)
and loss below \(106\) would survive all nonnegative charge
cutoffs. Replacing a prefix by one of no greater loss with
the same key preserves every continuation and its charges.
Such a pair would therefore give a passing terminal with
loss below \(106\). This proves \(I_4\leq20(n-3)-106\) for
saturated admissible pairs for \(n\geq13\).

\subsection{A matching witness}\label{app:witness}

Extend \(0110011001010\) and \(1010101010101\) by repeatedly
appending to each word the complement of its last bit.
For each \(13\leq n\leq35\), enumerating retained-position
sets and intersecting the two resulting output sets at each
radius gives profile \((0,0,0,20,20n-166)\).
At \(n=35\) the final jointly alternating interval consists
of positions \(9\) through \(35\) in one-based indexing and
has length \(27=U\) for \(T=4\). By Lemma~\ref{lem:family},
every further extension multiplies the profile by \(\lambda\)
in \(\mathbb Z[z]/(z^5)\). Since \(\lambda=1+z\bmod z^2\),
the profile formula and admissibility persist for all \(n\geq35\).

\section*{Methods}

The main theorem uses the greedy scan and exact formal power
series identities in Sections~\ref{sec:transfer} and~\ref{sec:families}.
The auxiliary computation uses integer multiplicities and loss
values, compares complete maps at consecutive lengths, and
enumerates distinct subsequences for the lower witness.
The supplementary program implements the
enumeration of \ref{app:enumeration} in Python using
integer arithmetic.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the standalone exact-arithmetic Python script \texttt{radius\_four\_certificate.py} for the finite radius-four verification.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}

@article{levenshtein,
  author  = {Levenshtein, Vladimir I.},
  title   = {Efficient reconstruction of sequences},
  journal = {IEEE Transactions on Information Theory},
  year    = {2001},
  volume  = {47},
  number  = {1},
  pages   = {2--22},
  doi     = {10.1109/18.904499}
}

@article{gabrysyaakobi,
  author  = {Gabrys, Ryan and Yaakobi, Eitan},
  title   = {Sequence reconstruction over the deletion channel},
  journal = {IEEE Transactions on Information Theory},
  year    = {2018},
  volume  = {64},
  number  = {4},
  pages   = {2924--2931},
  doi     = {10.1109/TIT.2018.2800044}
}

@article{phamgoyalkiah,
  author  = {Pham, Van Long Phuoc and Goyal, Keshav and Kiah, Han Mao},
  title   = {Sequence reconstruction problem for deletion channels: A complete asymptotic solution},
  journal = {Journal of Combinatorial Theory, Series A},
  year    = {2025},
  volume  = {211},
  pages   = {105980},
  doi     = {10.1016/j.jcta.2024.105980},
  note    = {Preprint: arXiv:2111.04255}
}

@inproceedings{wangfanglifu,
  author    = {Wang, Xiang and Fang, Weijun and Li, Han and Fu, Fang-Wei},
  title     = {Some new results on sequence reconstruction problem for deletion channels},
  booktitle = {2026 IEEE International Symposium on Information Theory (ISIT)},
  year      = {2026},
  pages     = {1--6},
  doi       = {10.1109/ISIT62367.2026.11653635},
  note      = {Full version: \href{https://arxiv.org/abs/2601.06503v2}{arXiv:2601.06503v2}}
}

@misc{sunge,
  author = {Sun, Yubo and Ge, Gennian},
  title  = {Extremal deletion-ball intersections under run-count and lower-order deletion-ball intersection constraints},
  year   = {2026},
  note   = {arXiv:2606.25822v1},
  doi    = {10.48550/arXiv.2606.25822}
}

@misc{wanglifuqary,
  author = {Wang, Xiang and Li, Han and Fu, Fang-Wei},
  title  = {On sequence reconstruction problem for {$q$}-ary deletion channels},
  year   = {2026},
  note   = {arXiv:2609.16837v1},
  doi    = {10.48550/arXiv.2609.16837}
}

@article{zhongzhang,
  author  = {Zhong, Wenjie and Zhang, Xiande},
  title   = {Reconstruction of hypermatrices from subhypermatrices},
  journal = {Journal of Combinatorial Theory, Series A},
  year    = {2025},
  volume  = {209},
  pages   = {105966},
  doi     = {10.1016/j.jcta.2024.105966}
}

@article{ericksonetal,
  author  = {Erickson, William Q. and Herden, Daniel and Meddaugh, Jonathan
             and Sepanski, Mark R. and Hammon, Cordell and Mohn, Jasmin
             and Ruiz-Bolanos, Indalecio},
  title   = {Young tableau reconstruction via minors},
  journal = {Journal of Combinatorial Theory, Series A},
  year    = {2025},
  volume  = {209},
  pages   = {105950},
  doi     = {10.1016/j.jcta.2024.105950}
}

@article{shallitshurzorcic,
  author  = {Shallit, Jeffrey and Shur, Arseny M. and Zorcic, Stefan},
  title   = {Power-free complementary binary morphisms},
  journal = {Journal of Combinatorial Theory, Series A},
  year    = {2024},
  volume  = {207},
  pages   = {105910},
  doi     = {10.1016/j.jcta.2024.105910}
}

@article{shietal,
  author  = {Shi, Minjia and Li, Shitao and Helleseth, Tor and Kim, Jon-Lark},
  title   = {Binary self-orthogonal codes which meet the {Griesmer} bound
             or have optimal minimum distances},
  journal = {Journal of Combinatorial Theory, Series A},
  year    = {2025},
  volume  = {214},
  pages   = {106027},
  doi     = {10.1016/j.jcta.2025.106027}
}
\endgroup
\end{document}